\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,booktabs,tabularx,tikz,fancyvrb}
\usetikzlibrary{patterns}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The minimum area translation cover for planar sets of diameter one},pdfauthor={Akatsuki Nishioka},
  pdfkeywords={translation cover, Lebesgue's universal cover, shape optimization, convex geometry, body of constant width}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Ast}{A_*}
\newcommand{\R}{\mathbb R}
\newcommand{\disk}{\mathbb D}
\title{The minimum area translation cover\\for planar sets of diameter one}
\author{Akatsuki Nishioka\thanks{Department of Mathematical and Computing Science, School of Computing, Institute of Science Tokyo, Ookayama 2-12-1, Meguro-ku, 152-8550, Tokyo, Japan. Email: \href{mailto:nishioka.a.2122@m.isct.ac.jp}{\nolinkurl{nishioka.a.2122@m.isct.ac.jp}}}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}
  {\LARGE\@title\par}\vspace{0.7em}
  {\large\@author\par}\vspace{0.25em}{\@date\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We resolve a translation-only variant of Lebesgue's universal covering problem that had remained open since at least 1980. We prove that Duff's truncated unit square is, up to congruence, the unique convex body of least area that contains a translate of every planar set of diameter one. Its area is $\pi/6+2\sqrt3-3$. The proof uses reflected Reuleaux triangles to compare vertical sections of an arbitrary cover. Equality forces the cover into a unit square, where the placement of each Reuleaux triangle is unique.
\end{abstract}
\noindent\textbf{Keywords.} Translation cover, Lebesgue's universal cover, shape optimization, convex geometry, body of constant width.
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\section{Introduction}
In 1914 Lebesgue asked P\'al to determine the least area of a convex set in the plane that can contain a congruent copy of every set of diameter one. For this classical universal cover problem, P\'al proved the existence of a minimizer and constructed a cover by cutting two corners from a regular hexagon \cite{Pal}. In 1977 B. C. Rennie proposed the translation version, in which each target keeps its orientation \cite[p.~475]{BC}. In 1980 Duff constructed a translation cover by trimming the four corners of the unit square along elliptic arcs \cite{Duff}. Bezdek and Connelly independently raised the translation problem in 1989 and later asked explicitly whether Duff's truncated square minimizes area \cite[p.~475]{BC}.

A \emph{translation cover} is a compact convex set $K\subset\R^2$ such that for every nonempty set $Y\subset\R^2$ of diameter at most one there exists $z\in\R^2$ with $z+Y\subset K$. Testing sets of diameter exactly one gives the same condition. A convex hull of positive diameter $t<1$ lies in its dilate by $1/t$ about any of its points, and a singleton lies in a unit segment. We write $|K|$ for its area.

Put $a=\pi/6$, $b=\sqrt3/2$ and $c=1-b$. The \emph{truncated square} $C_*$ is obtained from $Q=[0,1]^2$ by replacing its upper right corner by the arc
\begin{equation}\label{eq:corner}
 \gamma(t)=(\cos t,\cos(a-t)),\qquad 0\le t\le a,
\end{equation}
and treating the other three corners by reflection in the midlines of $Q$ (Figure~\ref{fig:cover}). The region on the center side of each arc is retained. The upper right arc is the concave graph $y=bx+\tfrac12\sqrt{1-x^2}$ for $b\le x\le1$, with horizontal tangent at $(b,1)$ and vertical tangent at $(1,b)$. In particular $C_*$ is convex.

\begin{theorem}\label{thm:main}
The truncated square is a translation cover. Every translation cover $K$ satisfies
\begin{equation}\label{eq:main}
 |K|\ge |C_*|=\frac{\pi}{6}+2\sqrt3-3.
\end{equation}
Equality holds if and only if $K$ is congruent to $C_*$.
\end{theorem}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=30mm,y=30mm,body/.style={draw=black,thick,fill=white},guide/.style={draw=black,densely dashed,thin},every node/.style={font=\small}]
\pgfmathsetmacro{\bb}{cos(30)}\pgfmathsetmacro{\cc}{1-\bb}
\begin{scope}
\draw[body] (1,\bb)
 -- plot[domain=0:30,samples=45,variable=\t] ({cos(\t)},{cos(30-\t)})
 -- (\cc,1)
 -- plot[domain=30:0,samples=45,variable=\t] ({1-cos(\t)},{cos(30-\t)})
 -- (0,\cc)
 -- plot[domain=0:30,samples=45,variable=\t] ({1-cos(\t)},{1-cos(30-\t)})
 -- (\bb,0)
 -- plot[domain=30:0,samples=45,variable=\t] ({cos(\t)},{1-cos(30-\t)})
 -- cycle;
\foreach \i in {0,1}\foreach \j in {0,1}{
\draw[guide] ({\i+(1-2*\i)*\cc},\j) -- (\i,\j) -- (\i,{\j+(1-2*\j)*\cc});}
\node at (0.5,0.5) {$C_*$};
\end{scope}
\begin{scope}[xshift=46mm]
\begin{scope}
\clip (0,0) rectangle (1.25,1.07);
\begin{scope}[scale=5.6,shift={(-0.826,-0.826)}]
\path[fill=white] (0.80,0.80)--(1,0.80)--(1,\bb)
 -- plot[domain=0:30,samples=65,variable=\t] ({cos(\t)},{cos(30-\t)}) -- (0.80,1) -- cycle;
\path[pattern=north east lines,pattern color=black] (1,\bb) -- (1,1) -- (\bb,1)
 -- plot[domain=30:0,samples=65,variable=\t] ({cos(\t)},{cos(30-\t)}) -- cycle;
\draw[black,thick] (1,0.80)--(1,\bb)
 -- plot[domain=0:30,samples=65,variable=\t] ({cos(\t)},{cos(30-\t)}) -- (0.80,1);
\draw[guide] (\bb,1)--(1,1)--(1,\bb);
\fill[black] (1,\bb) circle[radius=0.38pt] (\bb,1) circle[radius=0.38pt];
\end{scope}\end{scope}
\node[anchor=south] at (0.224,0.986) {$(b,1)$};
\node[anchor=west] at (0.995,0.224) {$(1,b)$};
\node[anchor=south west] at (0.977,0.975) {$(1,1)$};
\end{scope}
\end{tikzpicture}
\caption{The truncated square $C_*$ in its unit square, with the upper right corner enlarged. The dashed segments complete the sides of the square. Hatching in the enlargement marks the part removed.}\label{fig:cover}
\end{figure}

\paragraph{Proof outline.}
Inside a unit square, a Reuleaux triangle touches all four sides. As the orientation varies, the convex hull of its unique placements is precisely $C_*$ (Section~\ref{sec:square}). An arbitrary cover can be put in a strip whose width is its minimum width $L$. When $L>1$, a triangle can slide horizontally by $L-1$, and different triangles need not use the same shift. We account for this freedom by taking the maximum section length over each horizontal interval of length $L-1$. The area identity in Lemma~\ref{lem:area-identity} then divides the required lower bound into estimates at the two ends (Section~\ref{sec:ends}) and on the central interval (Section~\ref{pr:section}). Section~\ref{sec:strict} proves strictness for $L>1$ and identifies the equality case for $L=1$. Appendix~\ref{app:checks} gives the complete code for the finite arithmetic comparisons in the last two sections.

\begin{table}[!htbp]
\caption{Notation used throughout the proof.}\label{tab:notation}
\centering\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Symbol & Meaning \\ \midrule
$C_*,\,A_*$ & The truncated square and its area, $A_*=\pi/6+2\sqrt3-3$.\\
$a,\,b,\,c,\,J$ & $a=\pi/6$, $b=\cos a$, $c=1-b$, and $J=[c,b]$, on which the vertical sections of $C_*$ have length one.\\
$B,\,S$ & $1+B(x)$ is the section length of $C_*$ near an end. The section at $S(x)$ is paired with the one at $x$ by a Reuleaux triangle.\\
$L,\,d$ & Minimum width of $K$ and its excess over one, $d=L-1$.\\
$f,\,g,\,W$ & The vertical section of $K$ at $x$ is $[-g(x),f(x)]$, of length $W(x)=f(x)+g(x)$.\\
$h,\,m$ & The longest section has length $1+h$ and occurs at $x=m$.\\
$V,\,F$ & $V(x)=\max_{0\le t\le d} W(x+t)$ and $F(x)=(V(x)-1)/h$ when $h>0$.\\
$C,\,E$ & $C=\int_0^1 V-A_*$ and $E$ is the contribution of the two end intervals in \eqref{eq:ends}.\\
$\rho,\,M$ & The weight on $J$ left after pairing the end sections, and its integral $M=2\sqrt3-3$.\\
\bottomrule
\end{tabularx}
\end{table}
\section{The cover inside a unit square}\label{sec:square}
A unit Reuleaux triangle is the intersection of the three closed unit disks centered at the vertices of an equilateral triangle of side one. Its width, the distance between its two supporting lines with a prescribed normal, is one in every direction. Indeed, if the boundary arc about the vertex $O$ contains $O+u$, with $|u|=1$, one supporting line has normal $u$ at $O+u$. The vector $u$ lies between the unit vectors from $O$ to the other two centers. Every point of the triangle lies on the inward side of the two disk tangents at $O$, so $u\cdot (X-O)\ge0$ for every such point $X$. The parallel support at $O$ is therefore one unit away. The three arcs supply three intervals of normal directions of length $\pi/3$, and these intervals and their negatives cover the circle. In particular the diameter is one. Both coordinate projections have length one, so each orientation has exactly one translate in $Q$. Call this its normalized placement.

\begin{lemma}\label{lem:helly}
A compact convex set $K$ is a translation cover if it contains a translate of every orientation of the unit Reuleaux triangle.
\end{lemma}
\begin{proof}
Take three points at mutual distances at most one. Place a longest side at $(0,0),(t,0)$ with the third point above the axis, allowing collinearity. If $t>0$, the third point lies in both radius-$t$ disks about the two endpoints, hence in $[0,t]\times[0,bt]$. To see the height bound, the larger of $x^2$ and $(t-x)^2$ is at least $t^2/4$, so $y^2\le 3t^2/4$. The two lower corners of the rectangle have distance $t$ from $(t/2,bt)$, and the two upper corners have distance $t/2$. Convexity therefore puts the rectangle in the radius-$t$ disk about this third center. The three points thus lie in the Reuleaux triangle of side $t$ on these centers. Dilating it by $1/t$ about $(0,0)$ contains the original triangle by convexity. The case $t=0$ is immediate.

For a set $Y$ of diameter at most one a translation vector must belong to every set $K-y$, $y\in Y$. The preceding paragraph and the hypothesis give a common point for any three of these sets. For a subfamily of one or two sets we can repeat a point. Planar Helly's theorem \cite{Helly} gives a common point for every finite subfamily. Fixing any $y_0\in Y$ gives a compact set $K-y_0$ in which these closed intersections have the finite intersection property. Their total intersection is nonempty, as required.
\end{proof}

\begin{lemma}\label{lem:square}
The closed convex hull of the normalized Reuleaux triangles is $C_*$. Consequently $C_*$ is a translation cover and is contained in every translation cover lying in $Q$.
\end{lemma}
\begin{proof}
Consider a point $X$ of a normalized triangle in the upper right corner $[b,1]^2$, and write $X=(\cos p,\cos q)$ with $0\le p,q\le a$. Let $Y=(0,y_0)$ and $Z=(x_0,0)$ be points of the triangle on the left and bottom sides of $Q$. The distance bounds $|X-Y|,|X-Z|\le1$ give $|y_0-\cos q|\le\sin p$ and $|x_0-\cos p|\le\sin q$. Hence
\begin{equation}\label{eq:corner-test}
 y_0\ge\cos q-\sin p>0,\qquad x_0\ge\cos p-\sin q>0,\qquad
 1\ge |Y-Z|^2\ge 2-2\sin(p+q).
\end{equation}
The last inequality follows by adding the squares of the first two lower bounds. Since $p+q\in[0,\pi/3]$, it gives $p+q\ge a$, precisely the condition that $X$ lie on the retained side of \eqref{eq:corner}. Reflection proves containment at the other three corners.

Conversely, let $q=a-p$ and take equality in the first two inequalities of \eqref{eq:corner-test}. Then $X,Y,Z$ have all three distances equal to one. Their Reuleaux triangle has a left supporting line at $Y$. Indeed, the outward normals $Y-X$ and $Y-Z$ have negative horizontal components and vertical components of opposite weak signs. Their cone therefore contains $(-1,0)$. Likewise $Z-X$ and $Z-Y$ give the lower supporting line at $Z$. As the triangle has width one, this is its normalized placement. Hence every point of \eqref{eq:corner} occurs. Reflection gives the other arcs, and their convex hull includes the intervening segments and all of $C_*$. Lemma~\ref{lem:helly} proves that $C_*$ is a cover. A cover contained in $Q$ must contain every normalized placement, by uniqueness of the translation into $Q$.
\end{proof}

On $J=[c,b]$ the vertical sections of $C_*$ have length one. On $[0,c]$ and its reflection their lengths are $1+B(x)$ and $1+B(1-x)$, respectively, where
\begin{equation}\label{eq:candidate-area}
 B(x)=\sqrt3(1-x)+\sqrt{x(2-x)}-2,\qquad
 \Ast:=|C_*|=1+2\int_0^c B(x)\,dx=\frac\pi6+2\sqrt3-3.
\end{equation}
Since $C_*\subset Q$, we have $B\le0$ on $[0,c]$, with $B(c)=0$. For the integral in \eqref{eq:candidate-area}, reflect the upper right arc in the vertical midline. The resulting height is $b(1-x)+\sqrt{x(2-x)}/2$. Substitution $x=1-\cos t$ gives $\int_0^c\sqrt{x(2-x)}\,dx=\pi/12-\sqrt3/8$, and the integral of $\sqrt3(1-x)$ on the same interval is $\sqrt3/8$.
\section{Sliding vertical sections}\label{sec:sections}
Let $L$ be the minimum width of a translation cover $K$. Since $K$ contains a translate of the disk of radius $1/2$, we have $L\ge1$. For a unit vector $u$, the width is the difference between the largest and the smallest value of $u\cdot p$ on $K$. This is exactly $\max\{u\cdot z:z\in K-K\}$, where $K-K=\{p-q:p,q\in K\}$. Every supporting half-plane of this difference body thus contains the disk of radius $L$ about the origin. Their intersection gives
\begin{equation}\label{eq:diffdisk}
 L\disk\subset K-K,
\end{equation}
where $\disk$ is the closed unit disk. Rotate $K$ so that its horizontal width is $L$. The vector $(L,0)$ in \eqref{eq:diffdisk} is realized by two points of $K$ at the same height. Their horizontal separation already equals the width. A translation therefore puts the points at $(0,0),(L,0)$ and the horizontal projection at $[0,L]$. The intervening line segment belongs to $K$. Each vertical section can now be written as $[-g(x),f(x)]$ with $f,g\ge0$. Convexity makes $f$ and $g$ concave.
\begin{equation}\label{eq:normalization}
 W=f+g,\qquad d=L-1,\qquad h=\max_{[0,L]} W-1.
\end{equation}
The vector $(0,L)$ in \eqref{eq:diffdisk} is realized by two points in the same vertical section. Hence $1+h\ge L$, or $h\ge d$. Let $m$ be a maximum point of $W$. Reflecting in the line $x=L/2$ if necessary, we arrange that $m\le L/2$.

For a target whose horizontal projection is $[0,1]$, every admissible horizontal shift lies in $[0,d]$. We bound all possible shifts by the single function
\begin{equation}\label{eq:sliding}
 V(x)=\max_{0\le t\le d}W(x+t)\quad(0\le x\le1),\qquad
 C=\int_0^1 V(x)\,dx-\Ast .
\end{equation}
For two abscissae, choose maximizing shifts in \eqref{eq:sliding}. Their convex combination is an admissible shift at the corresponding intermediate abscissa. Concavity of $W$ now gives concavity of $V$. It equals $1+h$ whenever $[x,x+d]$ contains $m$. Enlarging a section to $V$ also counts parts of $K$ near the two ends of the strip. The correction is
\begin{equation}\label{eq:ends}
 E=\int_0^d\left(\max_{0\le x\le y}W(x)+\max_{L-y\le x\le L}W(x)\right)\,dy .
\end{equation}

\begin{lemma}\label{lem:area-identity}
The area of any translation cover in the normalization \eqref{eq:normalization} satisfies
\begin{equation}\label{eq:account}
 |K|-\Ast=C-d(1+h)+E.
\end{equation}
\end{lemma}
\begin{proof}
Fix a level $0<z<1+h$. By concavity, the set where $W\ge z$ is an interval $[u,v]\subset[0,L]$. The set where $V\ge z$ consists of the $x\in[0,1]$ for which $[x,x+d]$ meets $[u,v]$. It is $[u-d,v]\cap[0,1]$, of length
\[
 (v-u)+d-(d-u)_+-(v-1)_+,\qquad t_+=\max(t,0).
\]
Here the last two terms are precisely the lengths cut off at $0$ and $1$. In \eqref{eq:ends} the left maximum reaches level $z$ exactly for $y\ge u$, and the right one exactly for $y\ge L-v$. Within $[0,d]$ these sets of $y$ have lengths $(d-u)_+$ and $(v-1)_+$, respectively. Integrate the length identity over $z$. By writing each nonnegative function as the integral of its level indicators, the left side becomes $\int_0^1 V$, and the right side becomes $\int_0^L W+d(1+h)-E$. Since $|K|=\int_0^L W$, this proves \eqref{eq:account}.
\end{proof}

We will use the following consequence of concavity. For any concave function $\psi$, any $x\le s$ and any $i\le j$ for which the arguments are defined,
\begin{equation}\label{eq:swap}
 \psi(x+j)+\psi(s+i)\ge\psi(x+i)+\psi(s+j).
\end{equation}
Indeed the two inner arguments belong to $[x+i,s+j]$ and their sum equals the sum of its endpoints. The chord joining those endpoints proves \eqref{eq:swap}.

\begin{lemma}\label{lem:pairs}
For $x\in[0,c]$ put $S(x)=(1+x-\sqrt3\sqrt{x(2-x)})/2$. With $B$ from \eqref{eq:candidate-area}, one has
\begin{equation}\label{eq:pairs}
 \begin{aligned}
 V(x)+V(S(x))&\ge 2+B(x),\\
 V(1-x)+V(1-S(x))&\ge 2+B(x),\qquad V|_J\ge1 .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Set $x=1-\cos(a-t)$ and $s=1-\cos(a+t)=S(x)$ for $0\le t\le a$. The three points
\begin{equation}\label{eq:vertices}
 (x,\cos t),\qquad(s,0),\qquad (1,\sin(a+t))
\end{equation}
form an equilateral triangle of side one. Indeed the two vectors to its last vertex from the first and second are unit vectors with arguments $t-a,t+a$, separated by $2a=\pi/3$. At that last vertex the two outward circle normals enclose the positive horizontal direction. The associated Reuleaux triangle thus projects onto $[0,1]$. Translate it and its reflection in the horizontal axis into $K$, with horizontal shifts $e_+,e_-\in[0,d]$. For the first placement, the top of $K$ at $x+e_+$ and the bottom of $K$ at $s+e_+$ must differ by at least the vertical separation $\cos t$ of the first two vertices. For the reflected placement their roles are reversed. Thus \eqref{eq:vertices} gives
\begin{equation}\label{eq:mixed}
 f(x+e_+)+g(s+e_+)\ge\cos t,\qquad
 g(x+e_-)+f(s+e_-)\ge\cos t .
\end{equation}
Put $i=\min(e_+,e_-)$ and $j=\max(e_+,e_-)$. If $e_+=i$, apply \eqref{eq:swap} to the two $f$ terms in \eqref{eq:mixed}. In the other ordering apply it to the two $g$ terms. Adding gives $W(x+j)+W(s+i)\ge2\cos t=2+B(x)$. Equation \eqref{eq:sliding} gives the first bound in \eqref{eq:pairs}. Placing the two horizontally reflected targets gives the second bound, since reflection sends a shift $e$ to $d-e$ in the strip. At $t=0$ one has $x=s=c$ and $B(c)=0$, so $V(c),V(b)\ge1$. Concavity gives the bound on $J$.
\end{proof}

To integrate \eqref{eq:pairs}, we need to know how often a central section occurs as the partner of an end section. Extend $S$ and $B$ to the right end by $S(1-x)=1-S(x)$ and $B(1-x)=B(x)$ for $0\le x\le c$. For the left end, $s=S(x)$ decreases from $1/2$ to $c$ as $x$ increases from $0$ to $c$. The parametrization in \eqref{eq:vertices} gives
\[
 \left|\frac{dx}{ds}\right|
 =\frac{\sin(a-t)}{\sin(a+t)}
 =\frac{b(1-s)}{\sqrt{s(2-s)}}-\frac12 .
\]
Thus, when $x$ runs through the left end, the total weight transferred to a central point $s$ is $|dx/ds|$. Define the remaining weight by
\begin{equation}\label{eq:density}
 \rho(s)=\frac32-\frac{b(1-s)}{\sqrt{s(2-s)}}\quad(c\le s\le1/2),\qquad
 \rho(1-s)=\rho(s),\qquad M=\int_J\rho(s)\,ds=2\sqrt3-3 .
\end{equation}
Indeed each end transfers mass $c$, so the remaining mass is $|J|-2c$. The density increases from $0$ at $c$ to $1$ at $1/2$, with decreasing derivative $\rho^\prime(s)=b/[s(2-s)]^{3/2}$ on this half. Its symmetric extension is concave on $J$.

\begin{lemma}\label{lem:central-identity}
The excess $C$ in \eqref{eq:sliding} splits into two nonnegative integrals as follows.
\begin{equation}\label{eq:mass-identity}
 C=\int_J (V(x)-1)\rho(x)\,dx
   +\int_{[0,1]\setminus J}\bigl[V(x)+V(S(x))-2-B(x)\bigr]\,dx .
\end{equation}
\end{lemma}
\begin{proof}
In the second integral, the term $V(x)-1$ accounts for the two ends. The term $V(S(x))-1$ contributes $V-1$ on $J$ with weight $1-\rho$. Adding the first integral therefore gives $\int_0^1 (V-1)$, before accounting for $B$. By reflection and \eqref{eq:candidate-area}, the integral of $B$ over the two ends is $\Ast-1$. Subtracting it proves \eqref{eq:mass-identity}. Lemma~\ref{lem:pairs} gives the sign of each integrand.
\end{proof}

For $h>0$, divide \eqref{eq:mass-identity} by the height excess. The resulting profile is bounded above by one and is nonnegative on $J$.
\begin{equation}\label{eq:central}
 F=\frac{V-1}{h},\qquad
 \frac{C}{h}=\int_J F(x)\rho(x)\,dx+
 \int_{[0,1]\setminus J}\left[F(x)+F(S(x))-\frac{B(x)}h\right]dx .
\end{equation}
\section{Bounds at the two ends}\label{sec:ends}
The integral $E$ in \eqref{eq:ends} measures the section lengths near the
ends of the strip. We derive two lower bounds for it. The first uses the
difference disk \eqref{eq:diffdisk}. The second uses the outer arcs of two
particular Reuleaux triangles and retains the dependence on the height $1+h$.

\begin{lemma}\label{lem:disk}
The end contribution satisfies
\begin{equation}\label{eq:disk}
 E\ge J_D(d):=2d\int_0^1\sqrt u\sqrt{2d+(2-u)d^2}\,du .
\end{equation}
\end{lemma}
\begin{proof}
Fix $0\le y\le d$ and put $r=L-y$ and $t=\sqrt{y(2L-y)}$.
Both $(r,t)$ and $(r,-t)$ lie in the disk \eqref{eq:diffdisk}.
For each of these difference vectors the left point has abscissa in $[0,y]$
and the right point lies $r$ units farther to the right. Thus there exist
$u,v\in[0,y]$ such that
\[
 f(r+u)+g(u)\ge t,\qquad f(v)+g(r+v)\ge t .
\]
With $i=\min(u,v)$ and $j=\max(u,v)$, apply \eqref{eq:swap} to the
function whose two arguments are $i,r+j$. After this replacement, each of
$f$ and $g$ occurs at $j$ and at $r+i$. Consequently $W(j)+W(r+i)\ge2t$.
These points belong to the two end intervals in \eqref{eq:ends}. Their
maxima therefore sum to at least $2\sqrt{y(2L-y)}$. Integrating over $y$
and substituting $y=d\,u$ gives \eqref{eq:disk}.
\end{proof}

\begin{lemma}\label{lem:arcs}
If $0<d\le1/2$, there is a $q\in[0,1]$ such that
\begin{equation}\label{eq:arcraw}
\begin{aligned}
 E\ge{}& \frac{3d}{2}\left(\sqrt3-1-h-dq
              \sqrt{\frac{(1+h)^2}{L^2}-1}\right)\\
 &+\frac{d^2}{\sqrt3}
      \left[\frac12-\frac{2d}{9}
                  +\left(\frac12-\frac{2d}{3}\right)q^2\right].
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Take the Reuleaux triangle with vertices $(0,b),(1/2,0),(1,b)$ and its
reflection about the horizontal axis. Let $(dv_+,z_+)$ and $(dv_-,z_-)$
be translations placing them in $K$. Both $v_+$ and $v_-$ lie in $[0,1]$.
The parameter $q=|v_+-v_-|$ measures the difference of the two horizontal
shifts in units of $d$.

The point $(0,1+h)$ is the uppermost point of $K-K$ on the vertical axis.
Any supporting line there has the form $Y=1+h+tX$ because $K-K$
contains $L\disk$. Its distance from the origin is $(1+h)/\sqrt{1+t^2}$,
which must be at least $L$. In particular
\begin{equation}\label{eq:tilt}
 |t|\le\sqrt{(1+h)^2/L^2-1},\qquad
 f(x)+g(y)\le 1+h+t(x-y).
\end{equation}
The second inequality applies to the difference of the points
$(x,f(x))$ and $(y,-g(y))$. The two middle vertices have heights $z_+$
and $z_-$ in $K$. Their difference satisfies
$z_--z_+\le f(1/2+dv_-)+g(1/2+dv_+)\le1+h+dq|t|$.
Hence the signed heights of the outer vertices, measured upwards for the
first triangle and downwards for its reflection, satisfy
\begin{equation}\label{eq:anchors}
 A_++A_-\ge\sqrt3-1-h-dq|t|,\qquad A_+=b+z_+,\quad A_-=b-z_-.
\end{equation}

Consider the first triangle and abbreviate $v=v_+$. At the left end,
$0\le y\le dv$, the chord from $(0,0)$ to the outer vertex gives
$f(y)\ge A_+y/(dv)$ whenever $v>0$. From the vertex inward, $dv\le y\le d$,
the circle about the middle vertex gives
\begin{equation}\label{eq:rise}
 f(y)\ge A_++G(y-dv),\qquad G(s)=\sqrt{3/4+s-s^2}-b .
\end{equation}
The restriction $d\le1/2$ keeps this part on the upper arc. The same
formulas hold at the right end, for $f(L-y)$, with $v$ replaced by $1-v$.
Integrating the two chords gives $dA_+/2$, since their two base lengths
sum to $d$. Integrating the constant $A_+$ on the two remaining intervals
gives $dA_+$. The reflected triangle supplies the same estimates for $g$
with $A_-$. These estimates also hold for negative signed heights, and
an interval of length zero contributes zero. The integrand of
\eqref{eq:ends} dominates $W(y)+W(L-y)$, so all four estimates can be added.

It remains to integrate the rises in \eqref{eq:rise}. On $[0,1/2]$,
$G(0)=0$, $G^\prime(0)=1/\sqrt3$, and
$G^{\prime\prime}(s)=-(3/4+s-s^2)^{-3/2}\ge-8/(3\sqrt3)$.
Thus $G(s)\ge(s-4s^2/3)/\sqrt3$. Integrating this quadratic yields
\begin{equation}\label{eq:four-rises}
 \int_0^{dv}G(s)\,ds+\int_0^{d(1-v)}G(s)\,ds\ge
 \frac{d^2}{\sqrt3}\left[
  \left(\frac12-\frac{2d}{3}\right)(v^2+(1-v)^2)+\frac{2d}{9}\right].
\end{equation}
Here we used $v^3+(1-v)^3=3(v^2+(1-v)^2)/2-1/2$. Add
\eqref{eq:four-rises} for $v_+$ and $v_-$. The four squares add to
$1+q^2+(v_++v_--1)^2$, and their coefficient is positive. Dropping the
last square and adding $3d(A_++A_-)/2$ gives \eqref{eq:arcraw} by
\eqref{eq:tilt} and \eqref{eq:anchors}.
\end{proof}
\section{A lower bound for the central sections}\label{pr:section}

When $h>0$, the normalized profile $F=(V-1)/h$ equals one along a
whole interval and is nonnegative on $J$. Concavity therefore forces a
contribution to $C/h$ on both sides of this interval. If the interval
lies near the left end of the strip, part of that contribution falls
outside $J$. In that case we also integrate the first inequality
in \eqref{eq:pairs} near the left end.

The interval in the following lemma meets the small-width and perimeter estimates in Proposition~\ref{pr:strict}. We keep the full plateau length up to $d=37/200$. Beyond that point, the disk bound \eqref{eq:disk} is strong enough to use the same central estimate with its coefficient frozen.

\begin{lemma}\label{pr:bound}
If $7/100\le d\le27/100$ and $e=\min\{d,37/200\}$, then
\begin{equation}\label{pr:k}
                   C\ge\left(\frac{6}{25}+\frac e2\right)h .
\end{equation}
\end{lemma}

\begin{proof}
Recall that $F\le1$ and $F=1$ on $[\max(0,m-d),m]$, where
$m\le(1+d)/2$. We use only $e$ units of the available width.
Replace the right endpoint $m$ by $\max\{0,m-(d-e)/2\}$ and keep the
letter $m$ for this point. Then $m\le(1+e)/2$ and $F=1$ throughout
$[\max(0,m-e),m]$, a subinterval of the original plateau. Also $h\ge e$.

\emph{Two weights.}
Fix $u=1/25$. Keeping only the integral over $J$ in
\eqref{eq:central}, or also retaining the left paired remainder for
$u\le x\le c$, gives respectively
\begin{equation}\label{pr:weights}
 \frac Ch\ge\int_J F(x)\rho(x)\,dx,\qquad
 \frac Ch\ge\int_u^b F(x)w(x)\,dx-\frac{1}{h}\int_u^c B(x)\,dx .
\end{equation}
Here $w=1$ on $[u,S(u)]$ and $w=\rho$ on $(S(u),b]$. Indeed, the
retained terms give ordinary length measure on $[u,c]$ and its image
under $S$ on $[c,S(u)]$. The latter fills the original density $\rho$
to one. Thus $0\le w\le1$ and $\int_u^b w(x)\,dx=M+2(c-u)$.
The cutoff $u$ determines how much additional mass we use and how far
the left chord must extend beyond $J$. The choice $u=1/25$ also gives
$\sqrt{u(2-u)}=7/25$, simplifying the endpoint evaluations.

A chord from $(m,1)$ to $(b,0)$ falls short of the constant one by
$(x-m)/(b-m)$ on $[m,b]$. We use the following two weighted integrals
of such losses, with $D$ corresponding to a chord rising from the left,
\begin{equation}\label{pr:moments}
 D(v)=\int_c^v\frac{v-x}{v-c}\rho(x)\,dx,\qquad
 R(m)=\int_u^b\frac{(x-m)_+}{b-m}w(x)\,dx .
\end{equation}
Figure~\ref{fig:chords} illustrates the two losses for the weight $\rho$. In \eqref{pr:moments}, $c<v\le b$. For $m\ge S(u)$, reflection
in $1/2$ gives $R(m)=D(1-m)$. Differentiation in \eqref{pr:moments}
gives
\begin{equation}\label{pr:derivatives}
 0\le -R^\prime(m)\le\tfrac12,\qquad
 D^\prime(v)=\int_0^1 t\rho\big(c+t(v-c)\big)\,dt\in[0,1/2].
\end{equation}
For the first upper bound, integrate $(b-x)/(b-m)^2$ over $[m,b]$
with density one. For the second formula substitute $x=c+t(v-c)$
after differentiating.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=8mm,y=11mm, font=\small]
  \path[pattern=north east lines,pattern color=black] (0,0)--(0,1)--(2.3,1)--cycle;
  \path[pattern=north east lines,pattern color=black] (4.1,1)--(7.8,1)--(7.8,0)--cycle;
  \draw[thin] (0,0)--(7.8,0);
  \draw[densely dashed] (0,1)--(2.3,1) (4.1,1)--(7.8,1);
  \draw[thick] (0,0)--(2.3,1)--(4.1,1)--(7.8,0);
  \foreach \x/\lab in {0/c,2.3/{m-e},4.1/m,7.8/b} {
    \draw (\x,0)--(\x,-0.05) node[below] {$\lab$};}
  \node[anchor=east] at (-0.08,1) {$1$};
  \node[anchor=east] at (-0.08,0) {$0$};
\end{tikzpicture}
\caption{The plateau and its two chords when $c<m-e<m<b$. Their graph bounds $F$ from below. Weighting the two shaded regions by $\rho(x)$ gives the losses $D(m-e)$ and $D(1-m)$ used to obtain \eqref{pr:right}.}\label{fig:chords}
\end{figure}
\emph{Location of the plateau.}
We switch weights when the left end $m-e$ passes $\ell=47/200$.
Set $v=1-\ell-e$. Throughout the stated width range,
$c<\ell<S(u)<\ell+e<1/2$, since $S(u)=(26-7\sqrt3)/50$.

If $m\ge\ell+e$, the plateau lies in $J$. Integrate its chords to
$(c,0)$ and $(b,0)$ using the first weight in \eqref{pr:weights}.
This gives $C/h\ge M-D(m-e)-D(1-m)$.
The right side increases with $m$ up to $(1+e)/2$.
Indeed, $m-e\le1-m$, and for a fixed $t$ the corresponding
density arguments in \eqref{pr:derivatives} have sum at most one.
By symmetry and monotonicity of $\rho$ on $[c,1/2]$, the larger
argument then has the larger density. Taking $m=\ell+e$ gives
\begin{equation}\label{pr:right}
                    C/h\ge M-D(\ell)-D(v).
\end{equation}

If $m\le u+e$, the plateau begins at or to the left of $u$.
The second weight in \eqref{pr:weights} has only a right chord loss,
at most $R(0)$. To bound it, note that the first moment of $\rho$ is
$M/2$ by symmetry. The two added measures have combined first moment
$\int_u^c (x+S(x))\,dx\le(c-u)(c+S(u))$. Since $B\le0$ on $[0,c]$,
\begin{equation}\label{pr:near}
 \frac Ch\ge M+2(c-u)-R(0)
 \ge M\!\left(1-\frac1{2b}\right)+(c-u)\!\left(2-\frac{c+S(u)}b\right)
 =\frac{242\sqrt3-207}{625}>\frac13 .
\end{equation}
This exceeds $6/25+e/2$ even at $e=37/200$.

There remains $u+e\le m\le\ell+e$. Write $t=m-e$.
To the right of the plateau the loss for the second weight is at most
$R(m)$. On $[u,t]$ the density is one. The bound $F\le1$ and
\eqref{eq:pairs} imply $F(u)\ge-1+B(u)/h$. If $t\le c$, use the chord
from this ordinate to $(t,1)$. If $t\ge c$, use two chords, inserting
the lower ordinate $F(c)\ge0$. The corresponding upper bounds for
the left loss are
\begin{equation}\label{pr:loss}
 \begin{cases}
 \tfrac12(2-B(u)/h)(t-u),&u\le t\le c,\\[2pt]
 \tfrac12(3-B(u)/h)(c-u)+\tfrac12(t-c),&c\le t\le\ell .
 \end{cases}
\end{equation}
At $t=c$ the second bound is the larger. Both slopes are at least
$1/2$, whereas $R(m)$ can decrease at rate at most $1/2$ by
\eqref{pr:derivatives}. The resulting upper bound on the total loss therefore attains its
maximum at $t=\ell$. At that point $R(\ell+e)=D(v)$. Subtracting
the losses in \eqref{pr:weights} and collecting the terms gives
\begin{equation}\label{pr:left}
 \frac Ch\ge M+\frac{2c-u-\ell}{2}-D(v)-\frac{\epsilon}{h},\qquad
 \epsilon=\int_u^c B(x)\,dx-\frac{c-u}{2}B(u).
\end{equation}

Equations \eqref{pr:right} and \eqref{pr:left} explain the choice
of the switching point. Increasing $\ell$ improves the first bound,
since $D^\prime(v)\ge D^\prime(\ell)$ as above, and weakens the
second, since $D^\prime(v)\le1/2$. The rational point $47/200$ makes
both bounds exceed the same affine target $6/25+e/2$. We verify this
using the following bounds on three moments and a trapezoidal error,
\begin{equation}\label{pr:numbers}
 \begin{gathered}
 D(0.235)<0.0100,\qquad D(0.580)<0.1211,\qquad D(0.695)<0.1688,\\
 0\le\epsilon<\epsilon_0,\qquad \epsilon_0=0.00117 .
 \end{gathered}
\end{equation}
The three arguments are $\ell$ and the two endpoint values of
$v=1-\ell-e$. The right sides are outward rational bounds from the
quadrature formulas below.

\emph{Reduction to the endpoints.}
Subtract $6/25+e/2$ from \eqref{pr:right}. The derivative of the
result with respect to $e$ is $D^\prime(v)-1/2\le0$, so only
$e=37/200$ needs checking. There \eqref{pr:numbers} gives
$M-0.0100-0.1211>6/25+e/2$.
In \eqref{pr:left} replace $\epsilon/h$ by its upper bound
$\epsilon_0/e$. After subtracting $6/25+e/2$, the resulting function
is concave in $e$. To see this, differentiation of \eqref{pr:moments}
gives $(v-c)D^{\prime\prime}(v)=\rho(v)-2D^\prime(v)$.
At both endpoint values of $e$, direct substitution in
\eqref{eq:density} gives $\rho(1-\ell-e)>1/2+2e$.
Concavity of $\rho$ gives the same bound between the endpoints. Since
$v-c>2/5$ and $2D^\prime(v)\le1$, we obtain
\begin{equation}\label{pr:curvature}
 -e^3D^{\prime\prime}(v)\le\frac{e^3(1-\rho(v))}{v-c}
 <\frac52\max_{0\le y\le1/4}y^3(1/2-2y)
 =\frac52\frac{27}{32768}<2\epsilon_0 .
\end{equation}
The second derivative of the difference is
$-D^{\prime\prime}(v)-2\epsilon_0/e^3<0$, as claimed.
It therefore suffices to check at $e=7/100$ and $e=37/200$ that
\begin{equation}\label{pr:endpoints}
 M+\frac{2c-u-\ell}{2}-D(1-\ell-e)-\frac{\epsilon_0}{e}
 >\frac{6}{25}+\frac e2 .
\end{equation}
Substitution of the two moment bounds in \eqref{pr:numbers} proves
\eqref{pr:endpoints}. In particular $6/25$ is a common lower bound
on the intercepts obtained after subtracting $e/2$ in the two
chord estimates.

\emph{Verification of the moments.}
Let $r(x)=\sqrt{x(2-x)}$ and $z=\min(v,1-v)$. From
$\rho=3/2-br^\prime$ on $[c,1/2]$ and $r(c)=1/2$, integration by
parts in \eqref{pr:moments} yields
\begin{equation}\label{pr:quadrature}
 D(v)=\tfrac34(v-c)+\tfrac b2-
 \frac{b}{v-c}\left(\int_c^z r(x)\,dx+2b(v-1/2)_+\right).
\end{equation}
For $v>1/2$, split the integral at $1/2$ and reflect its right-hand
part. The two integrals of $r$ over $[1-v,1/2]$ cancel, and the
boundary term uses $r(1/2)=b$.

Since $B(c)=0$ and $B-r$ is affine, $\epsilon$ in \eqref{pr:left}
is exactly the error of the trapezoidal rule for $r$ on $[u,c]$.
It is nonnegative by concavity. For upper bounds on $D$ and
$\epsilon$, respectively, use
\begin{equation}\label{pr:quadrature-bounds}
 \begin{aligned}
 \int_c^z r(x)\,dx
 &\ge\frac{z-c}{6}\big[r(c)+4r((c+z)/2)+r(z)\big],\\
 \epsilon
 &\le\frac{c-u}{2}\big[r(y_-)+r(y_+)-r(u)-r(c)\big],
 \qquad y_\pm=u+\frac{c-u}{2}\left(1\pm\frac1{\sqrt3}\right).
 \end{aligned}
\end{equation}
Indeed $r^{(4)}(x)=-3[1+4(1-x)^2]/[x(2-x)]^{7/2}<0$.
The cubic interpolating $r$ at both endpoints and with a double node
at the midpoint lies below $r$ on $[c,z]$. The cubic with double nodes
at $y_-,y_+$ lies above $r$ on $[u,c]$. These signs follow from the
fourth-order interpolation remainder. Simpson's rule and the two-point
Gaussian rule integrate the respective cubics exactly, which gives
\eqref{pr:quadrature-bounds}.
Substitution in \eqref{pr:quadrature} and \eqref{pr:quadrature-bounds}
now gives \eqref{pr:numbers} by square-root bounds.
Appendix~\ref{app:checks} gives the full rational verification of these
bounds and the endpoint comparisons.
\end{proof}
\section{Strict inequality and the equality case}\label{sec:strict}
\begin{proposition}\label{pr:strict}
If $K$ is a translation cover and $L>1$, then $|K|>\Ast$.
\end{proposition}
\begin{proof}
By \eqref{eq:account} it suffices to prove $C+E>d(1+h)$.
We recall that $h\ge d$. When $d$ is small, the leading term of the arc
bound suffices. For intermediate widths we use the disk bound for large
$h$ and the arc bound for small $h$. For larger widths the disk and
perimeter estimates suffice on their own.

\smallskip\noindent
\emph{Small widths, $0<d\le 7/100$.}
We first show $C\ge(3\sqrt3-5)h$. If $m\in J$, the two chords from the
maximum $(m,1)$ of $F$ to the ends of $J$, where $F\ge0$, give
$\int_J F(x)\,dx\ge |J|/2$. On the left half of $J$, the density
$\rho$ and the symmetric concave function $(F(x)+F(1-x))/2$ are both
nondecreasing. Chebyshev's integral inequality on this half, followed
by reflection, gives $\int_J F(x)\rho(x)\,dx\ge(M/|J|)\int_J F(x)\,dx
\ge M/2$. If $m<c$, the chord from $(m,1)$ to $(b,0)$ instead gives
\[
 \int_J F(x)\rho(x)\,dx\ge\frac{M(b-1/2)}{b-m}
 \ge \frac{M(b-1/2)}b=3\sqrt3-5.
\]
Here the mean of $x$ under the symmetric density is $1/2$. These cases
exhaust $m\le L/2<b$, and $M/2>3\sqrt3-5$. Equation~\eqref{eq:central}
proves the claim.

Drop the positive second line of \eqref{eq:arcraw}, use $q\le1$, and
bound the square root there by $(1+h)/L$. With $\kappa=3\sqrt3-5$,
the identity \eqref{eq:account} now gives
\begin{equation}\label{st:small}
 |K|-\Ast\ge
 \left(\kappa-\frac52d-\frac{3d^2}{2L}\right)(1+h)
 -\kappa+\frac{3\sqrt3}{2}d .
\end{equation}
The coefficient of $1+h$ is positive throughout this interval, as is
seen by using $d\le7/100$, $L\ge1$, and $\sqrt3>173/100$. Hence we may
put $1+h=L=1+d$ on the right in \eqref{st:small}. The lower bound becomes
$d(\kappa+3\sqrt3/2-5/2-4d)>0$ by the same comparisons.

\smallskip\noindent
\emph{Intermediate widths, $7/100\le d\le r=37/200$.}
We first replace $J_D$ in \eqref{eq:disk} by an affine lower bound.
Rationalizing the difference of two square roots yields
\[
 \sqrt{2+y}=\sqrt2+\frac{y}{\sqrt{2+y}+\sqrt2}
 \ge 1.414+\frac{y}{1.540+1.415}\qquad(0\le y\le2r).
\]
The three decimals come from rounding $\sqrt2$ down and up and
$\sqrt{2+2r}$ up to three decimal places. Integrating this estimate
with $y=(2-u)d$ in \eqref{eq:disk} gives
\begin{equation}\label{st:disk}
 J_D(d)\ge G(d):=d^{3/2}\left[
 \frac43(1.414)+\frac{28d}{15(1.540+1.415)}\right]\ge j(d),
 \qquad j(d)=G(p)+G^\prime(p)(d-p).
\end{equation}
Indeed the two integrals of $2\sqrt u$ and $2\sqrt u(2-u)$ are
$4/3$ and $28/15$. The last inequality uses the tangent to the convex
function $G$ at $p=4/25$. This interior point has rational square root
$2/5$ and yields an overlap of the two bounds, as verified below.

For the arc bound, first use $d\le r$ in the square brackets of
\eqref{eq:arcraw}. Next complete the square in $q$, using
$Bq^2-3qT/2\ge-9T^2/(16B)$ for $B>0$. With
$1.732<\sqrt3<1.733$, the outward rounding to three decimal places gives
\begin{equation}\label{eq:arc}
 \begin{aligned}
 E&\ge\tfrac32d(1.732-1-h)+\alpha d^2
     -\lambda d^2\left(\frac{(1+h)^2}{(1+d)^2}-1\right),\\
 \alpha&=\frac{1/2-2r/9}{1.733},\qquad
 \lambda=\frac{9(1.733)}{16(1/2-2r/3)} .
 \end{aligned}
\end{equation}
Thus every coefficient in \eqref{st:disk} and \eqref{eq:arc} is rational.

Combining Lemma~\ref{pr:bound} with \eqref{eq:account} and the two end
bounds gives $|K|-\Ast\ge\max\{\mathcal D_d(h),\mathcal A_d(h)\}$, where
\begin{align}
 \mathcal D_d(h)&=(6/25-d/2)h-d+j(d),\label{st:D}\\
 \mathcal A_d(h)&=(6/25-d/2)h-d+\tfrac32d(1.732-1-h)+\alpha d^2
 -\lambda d^2\left(\frac{(1+h)^2}{(1+d)^2}-1\right).
 \label{st:R}
\end{align}
The disk bound \eqref{st:D} increases with $h$. To decide where it takes
over, set it equal to zero. The resulting height is
\begin{equation}\label{st:switch}
 h_0(d)=\frac{d-j(d)}{6/25-d/2},\qquad
 s(d)=h_0(p)+h_0^\prime(p)(d-p).
\end{equation}
The tangent $s(d)$ gives a quadratic disk bound and will allow us to reduce the arc comparison to a quadratic as well. Indeed $\mathcal D_d(s(d))$ is a quadratic with a
double zero at $p$, since $\mathcal D_d(h_0(d))=0$. Its leading coefficient
is $-h_0^\prime(p)/2>0$. Hence the disk bound is strictly positive
whenever $h>s(d)$.

It remains to treat $d\le h\le s(d)$. The arc bound \eqref{st:R} is
concave in $h$, so we only need to check both endpoints. At $h=d$ its
last term vanishes, and $\mathcal A_d(d)/d$ is an affine function of
$d$ positive at $7/100$ and $r$. For $h=s(d)$, factor the last term as
\begin{equation}\label{st:secant}
 d^2\left(\frac{(1+s(d))^2}{(1+d)^2}-1\right)
 =(s(d)-d)\frac{d^2(2+s(d)+d)}{(1+d)^2}.
\end{equation}
The last fraction is convex on $[7/100,r]$. Indeed, writing
$2+s(d)+d=A+Bd$, its second derivative is
$[2A+(6B-4A)d]/(1+d)^4$, whose numerator is positive at both
endpoints. Replace this fraction in \eqref{st:secant} by its endpoint
secant. Since $s(d)-d\ge0$ in the case under consideration, this gives
a lower bound for \eqref{st:R}, now quadratic in $d$.

For clarity, if this quadratic is $a_0+a_1v+a_2v^2$ in $v=d-p$, its
coefficients satisfy
\begin{equation}\label{st:positive}
 a_0>1/10000,\qquad |a_1|<1/50,\qquad a_2>1 .
\end{equation}
Consequently $\mathcal A_d(s(d))>(|v|-1/100)^2\ge0$. All the arithmetic
from \eqref{st:switch} through \eqref{st:positive} is reproduced in
Appendix~\ref{app:checks}. It suffices to form the tangent by the quotient
rule and the secant by linear interpolation. The values of a quadratic $Q$ at $v=0$ and $v=\pm t$ give $a_0=Q(0)$, $a_1=(Q(t)-Q(-t))/(2t)$ and $a_2=((Q(t)+Q(-t))/2-Q(0))/t^2$. The code uses $t=1/100$, so all three evaluation points lie in the width interval after translation by $p$.

\smallskip\noindent
\emph{Large widths, $d\ge r$.}
For $r\le d\le27/100$, Lemma~\ref{pr:bound} freezes the coefficient of
$h$ at $6/25+r/2$. Since this exceeds $d$ and $h\ge d$,
\eqref{eq:account} and \eqref{eq:disk} give
\begin{equation}\label{st:large}
 |K|-\Ast\ge d\,[6/25+r/2-1-d+J_D(d)/d].
\end{equation}
The bracket increases. Indeed, for $a=2-u\ge1$, the identity
$(1+ad)^2-a(2d+ad^2)=1$ shows that the derivative of
$\sqrt{2d+ad^2}$ exceeds $\sqrt a\ge1$. Thus
$(J_D(d)/d)^\prime>2\int_0^1\sqrt u\,du=4/3$.
At $d=r$, substituting the tangent $j(r)$ from \eqref{st:disk} into
\eqref{st:large} already gives a positive lower bound, as checked in
Appendix~\ref{app:checks}.

Finally $K$ contains a disk of radius $1/2$. Triangulating a
circumscribed polygon from the center of this disk gives area at least
one quarter of its perimeter, and passage to the limit gives
$|K|\ge P(K)/4$. Cauchy's projection formula gives $P(K)\ge\pi L$, since
the width in every direction is at least $L$. For polygons the formula
follows by adding absolute edge projections, which count each projection
of the body twice, and then integrating over a half-circle. Approximation
gives the formula for $K$. For $d\ge27/100$ it follows that
$|K|\ge 127\pi/400>\Ast$. For the last comparison, $127/400-1/6=181/1200$, and $\pi>31/10$ together with $\sqrt3<1.733$ suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:square} and \eqref{eq:candidate-area} give an admissible cover of the stated area. Proposition~\ref{pr:strict} gives strict inequality when the minimum width exceeds one. It remains to consider $L=1$. In this case $d=0$, $E=0$ and $V=W$. Equations \eqref{eq:account}, \eqref{eq:mass-identity} give \eqref{eq:main}. At equality the central integral in Lemma~\ref{lem:central-identity} vanishes because both terms in \eqref{eq:mass-identity} are nonnegative. The density $\rho$ in \eqref{eq:density} is positive on the interior of $J$ and $W$ is continuous there, so \eqref{eq:pairs} implies $W(1/2)=1$.

A disk of radius $1/2$ translated into $K$ has its center on $x=1/2$. The section of $K$ at that coordinate is a closed interval of length one containing the vertical diameter of the disk, also of length one. The two intervals coincide, so the upper and lower poles of the disk both belong to $\partial K$. A supporting line to $K$ at either pole must also support the disk there, so it is horizontal. These two lines enclose $K$ in a unit square. Lemma~\ref{lem:square} shows that $K$ contains the corresponding copy of $C_*$. Nested convex bodies of equal positive area coincide, since a point outside the smaller body and an interior disk of that body span positive area outside it. This proves necessity. Conversely congruence preserves area and the translation-cover property, as the target family is invariant under orthogonal maps.
\end{proof}
\section*{AI disclosure}
The author developed the proof in collaboration with ChatGPT. ChatGPT generated this version of the manuscript, including its LaTeX source and verification code. The author plans to revise the manuscript and then post the final version on arXiv.

A preliminary version of this manuscript was first released on GitHub on November 23, 2026. An accompanying Lean formalization generated by ChatGPT was subsequently added to the same repository and is available at
\begin{center}
\url{https://github.com/nishioka97/minimum-area-translation-cover-proof}
\end{center}

\clearpage
\appendix
\section{Verification of the arithmetic}\label{app:checks}
The following program for Python~3.8 or later checks the moment and quadrature bounds in Lemma~\ref{pr:bound} and the rational comparisons in Proposition~\ref{pr:strict}. It uses the standard library of Python~3.8 or later. Run \texttt{python3 check\_arithmetic.py} to reproduce the checks. Successful execution prints \texttt{All rational comparisons passed.}

All decimal literals passed to \texttt{Fraction} are strings and thus represent exact rationals. For a nonnegative rational $x$ and $n=10^8$, the function \texttt{root} returns
\begin{equation}\label{app:root}
 r=\frac{\lfloor\sqrt{\lfloor n^2x\rfloor}\rfloor}{n},
 \qquad r\le\sqrt{x}<r+\frac1n .
\end{equation}
The integer square root computes the numerator exactly. Eight decimal places suffice to separate all the bounds in \eqref{pr:numbers}. In \texttt{moment\_upper}, we use $c_0\le c\le c_1$ and the fact that $x\mapsto\sqrt{x(2-x)}$ increases on $[0,1]$. Substituting lower ordinates and the lower interval length into the Simpson sum gives a lower bound on the integral in \eqref{pr:quadrature}, hence an upper bound on the moment. The Gaussian sum in \eqref{pr:quadrature-bounds} provides an upper bound on the error. The code takes upper endpoints for both nodes and both ordinates.

For the width comparison, \texttt{switch} evaluates the tangent to the height where the disk bound vanishes, and \texttt{secant} joins the two endpoint values of the function in the arc bound. After these substitutions both bounds are polynomials of degree at most two in $v=d-4/25$. Their values at $v=0,\pm1/100$ determine the coefficients exactly. The last three evaluations in the program thus check the two polynomial comparisons throughout the width interval.

\begin{Verbatim}[fontsize=\small,baselinestretch=0.97]
from fractions import Fraction as Q
from math import isqrt

left, pivot, right = Q(7, 100), Q(4, 25), Q(37, 200)
half = Q(1, 2)
grid = 10**8
step = Q(1, grid)


def root(x):
    """Lower endpoint of an enclosure of sqrt(x) of length 1/grid."""
    return Q(isqrt((x * grid**2) // 1), grid)


def arc(x):
    return root(x * (2 - x))


b0 = root(Q(3, 4))
b1 = b0 + step
c0, c1 = 1 - b1, 1 - b0


def moment_upper(v):
    z = min(v, 1 - v)
    simpson = (z - c1) * (half + 4 * arc((c0 + z) / 2) + arc(z)) / 6
    integral = simpson + 2 * b0 * max(0, v - half)
    return 3 * (v - c0) / 4 + b1 / 2 - b0 * integral / (v - c0)


def check_profile():
    u, ell = Q(1, 25), Q(47, 200)
    assert c1 < ell < (26 - 14 * b1) / 50
    assert (26 - 14 * b0) / 50 < ell + left and ell + right < half
    eps = Q("0.00117")
    # Use upper endpoints for both Gaussian nodes and both heights.
    low_node = u + (c1 - u) * (1 - 1 / (2 * b1)) / 2
    high_node = u + (c1 - u) * (1 + 1 / (2 * b0)) / 2
    excess = arc(low_node) + arc(high_node) + 2 * step - Q(7, 25) - half
    assert (c1 - u) * excess / 2 < eps
    assert Q(5, 2) * Q(27, 32768) < 2 * eps

    mass = 4 * b0 - 3                   # lower bound for the mass M
    assert (242 * (2 * b0) - 207) / 625 > Q(1, 3)
    assert moment_upper(ell) < Q("0.0100")
    for e, cap in [(left, Q("0.1688")), (right, Q("0.1211"))]:
        v = 1 - ell - e
        assert moment_upper(v) < cap
        assert v - c1 > Q(2, 5)
        assert Q(3, 2) - b1 * v / arc(1 - v) > half + 2 * e
        lower = mass + (2 * c0 - u - ell) / 2 - cap - eps / e
        assert lower > Q(6, 25) + e / 2
    assert mass - Q("0.0100") - Q("0.1211") > Q(6, 25) + right / 2


# Value and derivative of d^(3/2) (a + t*d) at pivot = (2/5)^2.
sqrt2_lo, sqrt2_hi = Q("1.414"), Q("1.415")
sqrt_hi = Q("1.540")                  # upper bound for sqrt(2 + 2*right)
a = 4 * sqrt2_lo / 3
t = Q(28, 15) / (sqrt2_hi + sqrt_hi)
disk_value = Q(2, 5) * pivot * (a + t * pivot)
disk_slope = Q(2, 5) * (3 * a + 5 * t * pivot) / 2


def disk_tangent(d):
    return disk_value + disk_slope * (d - pivot)


# Apply the quotient rule to (d - disk_tangent(d))/(6/25 - d/2).
denom = Q(6, 25) - pivot / 2
height = (pivot - disk_value) / denom
height_slope = (1 - disk_slope + height / 2) / denom


def switch(d):
    return height + height_slope * (d - pivot)


def secant(d):
    def value(x):
        return x**2 * (2 + switch(x) + x) / (1 + x)**2
    weight = (d - left) / (right - left)
    return (1 - weight) * value(left) + weight * value(right)


# Rounded arc coefficient and resulting tilt-loss coefficient.
sqrt3_lo, sqrt3_hi = Q("1.732"), Q("1.733")
arc_constant = (half - 2 * right / 9) / sqrt3_hi
arc_tilt = Q(9, 16) * sqrt3_hi / (half - 2 * right / 3)


def bounds(v):
    d = pivot + v
    h = switch(d)
    common = (Q(6, 25) - d / 2) * h - d
    disk = common + disk_tangent(d)
    arcs = common + 3 * d * (sqrt3_lo - 1 - h) / 2
    arcs += arc_constant * d**2 - arc_tilt * (h - d) * secant(d)
    return disk, arcs


def check_widths():
    small_root = Q(173, 100)
    small_mass = 3 * small_root - 5
    assert small_mass - 5 * left / 2 - 3 * left**2 / 2 > 0
    assert small_mass + 3 * small_root / 2 - Q(5, 2) - 4 * left > 0
    assert sqrt3_lo**2 < 3 < sqrt3_hi**2
    assert Q(181, 1200) * Q(31, 10) + 3 > 2 * sqrt3_hi
    assert sqrt2_lo**2 < 2 < sqrt2_hi**2
    assert 2 + 2 * right < sqrt_hi**2
    assert height_slope < 0 and switch(right) >= right
    base = Q(6, 25) - 1 + 3 * (sqrt3_lo - 1) / 2
    assert arc_constant < 2 and base + (arc_constant - 2) * right > 0
    assert disk_tangent(right) + right * (Q(6, 25) - right / 2 - 1) > 0

    # Positivity of the second derivative justifies the endpoint secant.
    a0, a1 = 2 + switch(0), 1 + height_slope
    for d in (left, right):
        assert 2 * a0 + (6 * a1 - 4 * a0) * d > 0

    # The three samples determine each quadratic in v = d - pivot.
    delta = Q(1, 100)
    values = []
    for v in (-delta, 0, delta):
        disk, arcs = bounds(v)
        assert disk == -height_slope * v**2 / 2
        values.append(arcs)
    low, const, high = values
    linear = (high - low) / (2 * delta)
    quadratic = ((high + low) / 2 - const) / delta**2
    assert const > Q(1, 10000) and abs(linear) < Q(1, 50)
    assert quadratic > 1


if __name__ == "__main__":
    if not __debug__:
        raise SystemExit("Run without -O so that assertions are checked.")
    check_profile()
    check_widths()
    print("All rational comparisons passed.")
\end{Verbatim}
\end{document}